\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=27mm,top=25mm,bottom=25mm,headheight=23pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{microtype,xcolor}
\usepackage{graphicx}
\usepackage{tikz,fancyhdr,titlesec,caption}
\usepackage{hyperref}
\definecolor{ink}{HTML}{152D41}
\definecolor{sea}{HTML}{006B6A}
\definecolor{clay}{HTML}{A74522}
\definecolor{slate}{HTML}{445C6D}
\definecolor{hair}{HTML}{B2C6CD}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdftitle={Sharp moment thresholds and height extension for lattice-point counts in polygonal bands and convex polygons},
 pdfauthor={H. Matsunami},pdfsubject={Preprint, 29 December 2026}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\renewcommand{\headrule}{\hbox to\headwidth{\color{hair}\leaders\hrule height .45pt\hfill}}
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.65em}{}
\titleformat{\subsection}{\large\sffamily\bfseries\color{ink}}{\textcolor{sea}{\thesubsection}}{.6em}{}
\titlespacing*{\section}{0pt}{12pt}{7pt}
\titlespacing*{\subsection}{0pt}{10pt}{5pt}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\Law}{\mathcal L}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\lead}[1]{\par\noindent{\sffamily\bfseries\color{sea}#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newtheoremstyle{plainblue}{7pt}{7pt}{\itshape}{}{\sffamily\bfseries\color{sea}}{.}{.5em}{}
\theoremstyle{plainblue}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newcommand{\bfu}{\boldsymbol u}
\newcommand{\zero}{\boldsymbol 0}
\begin{document}
\noindent{\fontsize{19.1}{23.8}\selectfont\bfseries\color{ink}Sharp moment thresholds and height extension\\
for lattice-point counts in polygonal bands\\
and convex polygons\par}
\vspace{11pt}
\noindent{\sffamily\color{ink}\textbf{H. Matsunami}\hspace{10pt}Independent researcher, Japan\hfill
\small\href{https://orcid.org/0009-0007-7259-3991}{\textcolor{sea}{ORCID 0009-0007-7259-3991}}\par}
\vspace{7pt}
\noindent\begin{minipage}{\linewidth}\small
\textbf{\textcolor{sea}{Abstract.}}
We count points of a uniformly translated square lattice inside a polygon as its height
varies. In each of two models with known horizontal width \(a\), the least positive integer
\(r\) for which the first \(r\) raw moment curves on \(0<h<1\) determine
the marginal count laws there is \(\lceil a\rceil\).
For bands above a fixed polygonal graph, these laws determine the marginals at
every positive height. Parity encoded in the graph proves sharpness.
For each \(a>1\), we construct centrally symmetric convex polygons sharing
a vertical X-ray chosen for that width. Their covariogram values at
\((d,0)\), \(d=1,\ldots,\lceil a\rceil-1\), vary independently near the baseline values.
This proves sharpness under vertical scaling even for a pair sharing that X-ray.
Extension fails in the general convex model.
For any \(1\le B<H\) and any width, two parallelograms (held fixed across heights) can have identical
laws throughout \(0<h\le B\) and different laws at \(H\). With equal vertical
section lengths imposed, the boundary for universal extension is width one.
\end{minipage}
\par\vspace{5pt}
\section{Two questions about the count}\label{sec:intro}
Two polygonal bands of width three can have equal means and variances
at \emph{every} height yet have different probabilities of being empty at height \(1/4\).
What order of moments rules out this ambiguity? If we know even the full
distribution for all small heights, how far does that information extend?

Take independent \(U,V\) uniform on \([0,1)\). In an open region \(D_h\), put
\begin{equation}\label{eq:model}
 N_h=\#\big((\Z^2+(U,V))\cap D_h\big),\qquad
 P_h(z)=\E z^{N_h},\qquad n=\lceil a\rceil .
\end{equation}
We fix the known real width \(a>0\). Two choices of \(D_h\) will be used.

\lead{Fixed profiles}
For a continuous piecewise linear function \(\psi:(0,a)\to\R\)
with finitely many pieces, take
\begin{equation}\label{eq:band}
 D_\psi(h)=\{(x,y):0<x<a,\ \psi(x)<y<\psi(x)+h\}.
\end{equation}
\lead{Convex deformations}
Let \(K\) be a bounded closed convex polygon with nonempty interior and
horizontal projection \([0,a]\). Its vertical sections \(J(x)=[\ell(x),u(x)]\)
satisfy \(0\le w(x)=u(x)-\ell(x)\le1\), including at the ends.
For a fixed outer slope \(s\in\R\), take
\begin{equation}\label{eq:convex}
 D_{K,s}(h)=\{(x,sx+hy):(x,y)\in K^\circ\}.
\end{equation}
Thus the lower edge at \(x\) is \(sx+h\ell(x)\) and the local thickness
is \(hw(x)\). Convexity makes \(\ell\) convex and \(u\) concave, and both
are continuous piecewise linear by the finite edge description.

\begin{center}
\begin{minipage}{\linewidth}\small
\captionof{table}{The data of one vertical interval at a fixed abscissa \(x\).
Only the last two columns can vary with the height.}\label{tab:motion}
\medskip
\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Model & Fixed object & Lower endpoint & Length\\
\midrule
Polygonal band & \(\psi\) & \(\psi(x)\) & \(h\)\\
Convex polygon & \(K,s\) & \(sx+h\ell(x)\) & \(hw(x)\)\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\newpage
\subsection{What is held fixed}\label{sec:results}
Choose two objects in the same model at the same width. Primes refer to
the second object. The two profiles, or both polygons and their outer slopes,
stay fixed across heights. We allow \(s\ne s'\). For a positive integer \(r\)
and a height interval \(I\), write
\begin{equation}\label{eq:main}
\begin{aligned}
 \mathcal M_r&:\quad \E N_h^j=\E(N'_h)^j &&(1\le j\le r,\ 0<h<1),\\
 \mathcal D(I)&:\quad \Law(N_h)=\Law(N'_h) &&(h\in I).
\end{aligned}
\end{equation}
Write \(I_0=(0,1)\) and \(I_+=(0,\infty)\). All data are exact.
We compare the marginal distributions one height at a time. Neither a
joint law across heights nor equality at each labelled shift is required.

\begin{theorem}[Fixed profiles]\label{thm:band}
Each of the implications \(\mathcal M_r\Rightarrow\mathcal D(I_0)\) and
\(\mathcal M_r\Rightarrow\mathcal D(I_+)\) holds for every pair of width \(a\)
if and only if \(r\ge n\), equivalently \(a\le r\).
In fact \(\mathcal D(I_0)\Rightarrow\mathcal D(I_+)\) at every width.
\end{theorem}

\begin{theorem}[Convex deformations]\label{thm:cv}
The implication \(\mathcal M_r\Rightarrow\mathcal D(I_0)\) holds for every
pair of width \(a\) if and only if \(r\ge n\). For \(a>1\) the lower bound
holds even among centrally symmetric polygons of total vertical span one
with a common function \(w\) (chosen for \(a\)), \(\max w=1\), and \(s=s'=0\).
\end{theorem}

\begin{theorem}[Extension in the convex model]\label{thm:extend}
For each \(a>0\) and each \(1\le B<H\) there are two parallelograms,
with \(s=s'=0\), satisfying \(\mathcal D((0,B])\) but having different laws
at \(H\). For \(a>1\) they can even share a suitable constant section length.
Among pairs with \(w=w'\), the implication \(\mathcal D(I_0)\Rightarrow
\mathcal D(I_+)\) holds universally exactly when \(a\le1\).
\end{theorem}

\begin{center}
\begin{minipage}{\linewidth}\small
\captionof{table}{The two lower bounds and the separate extension question.
The separation column concerns the witnesses for insufficient moments.}\label{tab:contrast}
\medskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Model & Least local order & Separation for \(r<n\) & Extension in general\\
\midrule
Fixed profile & \(n\) & At \(h_*=1/4\) & All heights\\
Convex deformation & \(n\) & Every \(0<h\le1\) & Can fail beyond any \(B\ge1\)\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}
The upper bound counts columns. The challenge is to make \emph{one pair}
realize matching moment curves. Section~\ref{sec:bands} encodes parity
in two profiles. The geometric core of the convex argument is
Theorem~\ref{thm:local}, which varies finitely many overlap areas independently
while preserving every vertical section length. In Section~\ref{sec:extension}
the pair may depend on both the observation window and the target height.

\lead{Why the classes differ}
A convex fixed-profile band has a convex lower graph and a concave
upper graph. As the graphs differ by a constant, the profile is affine.
A nonaffine band therefore lies outside the convex class, and a triangle
with variable section lengths lies outside the band class. The classes
meet, for instance, at a rectangle with a fixed shear. They support
different kinds of variation. In a band the starts of the column intervals
stay fixed while all lengths increase equally. In a convex deformation even
the starts may move with \(h\). In a column at \(x\), the integer part of the
length is now \(\lfloor hw(x)\rfloor\). Thus one cannot generally use
the common complementary window and uniform integer increment below.

\newpage
\section{A common upper bound}\label{sec:common}
At a fixed \(h>0\) only finitely many lattice indices can contribute as
the shift varies. Boundary hits lie on finitely many line segments in the
shift square and have probability zero. All such exclusions are made at
the height in question.

\lead{Area and pairs}
Integrate the count over the shift square and translate the square by
each lattice index. These translates tile the plane. For the square of the
count, group ordered pairs by their integer difference \(v\), then apply the
same tiling to the starting point. Thus at \emph{any} height,
\begin{equation}\label{eq:area}
 \E N_h=|D_h|,\qquad \E N_h^2=\sum_{v\in\Z^2}|D_h\cap(D_h+v)|.
\end{equation}
Only finitely many summands are nonzero. The mean is \(ah\) in
\eqref{eq:band} and \(h|K|\) in \eqref{eq:convex}, by vertical integration
and the determinant of the deformation, respectively.

\lead{A shared phase}
Put \(m_0=\lfloor a\rfloor\), \(\alpha=a-m_0\), and
\(b=a-n+1\in(0,1]\). Given \(U=t\in(0,1)\), the columns are
\(x_i=t+i\) for \(0\le i<M(t)\). Counting integers \(0\le i<a-t\) gives
\begin{equation}\label{eq:columns}
 M(t)=m_0+\one_{\{t<\alpha\}},\qquad
 \Pr(M=m_0)=1-\alpha,\qquad\Pr(M=m_0+1)=\alpha .
\end{equation}
In particular \(M=n\) for \(0<t<b\) and \(M=n-1\) for \(b<t<1\).
At integer widths the latter interval is empty.

For \(0<h\le1\) each column holds at most one point. Project its open
vertical interval onto \(\R/\Z\), obtaining a positive-direction arc \(I_i\).
An interval of length one omits only its endpoint phase. The starts and
lengths are \((\psi(x_i),h)\) or \((sx_i+h\ell(x_i),hw(x_i))\), respectively.
In \(\sum_i\one_{I_i}(V)=N_h\) every column uses the same \(V\).
Selecting \(j\) hit columns and integrating first in \(V\) gives
\begin{equation}\label{eq:bin}
 B_j(h)=\E\binom{N_h}{j}
 =\int_0^1\sum_{|S|=j}\left|\bigcap_{i\in S} I_i\right|dt,\quad
 P_h(z)=1+\sum_{j=1}^n B_j(h)(z-1)^j .
\end{equation}
The sum is over column subsets. The polynomial follows by expanding
\((1+(z-1))^{N_h}\). The variance is \(2B_2+B_1-B_1^2\), with \(B_j=0\)
for \(j>n\).

\begin{lemma}[Finite support]\label{lem:finite}
At each \(0<h\le1\), moments through order \(n\) determine the law.
\end{lemma}
\begin{proof}
The binomial polynomials of degrees \(0,\ldots,n\) give a triangular change
of basis with diagonal \(1/j!\). Equivalently, for \(0\le k\le n\),
\begin{equation}\label{eq:lagrange}
 \Pr(N_h=k)=\E Q_k(N_h),\qquad
 Q_k(x)=\prod_{\substack{0\le i\le n\\ i\ne k}}\frac{x-i}{k-i}.
\end{equation}
These are the indicator polynomials on the possible counts. The constant
moment is one. When \(a\le1\) the count is Bernoulli and one is already
the least allowed positive order.
\end{proof}

\lead{A check at small widths}
For \(a>1\) use the same rectangle \(K=[0,a]\times[0,1]\) with slopes
\(0\) and \(1/2\). The means agree. For \(0<h\le1/2\) only pairs at odd
column differences lose their overlap \(h\). From \eqref{eq:columns} the mean
number of pairs at difference \(d\) is \(\E(M-d)_+=(a-d)_+\).
Thus the second moment for slope zero exceeds the other by
\(2h\sum_{1\le d<n,\ d\ {\rm odd}}(a-d)>0\). This already proves sharpness
for \(1<a\le2\). We next treat all widths.

\newpage
\section{Fixed profiles}\label{sec:bands}
\subsection{Separating the two column counts}\label{sec:columns}
For any \(h>0\) write \(C_h(y,v)=\#\{q\in\Z:y<v+q<y+h\}\).
The count is the sum of \(C_h(\psi(U+i),V)\) over the \(M\) columns.
For \(0<h<1\) each hit corresponds to a lift of the starting phase in
\((V-h,V)\). Its complementary window is \((V-1,V-h)\) up to endpoints.
Conditional on \(U\), the fractional part of \(V-h\) remains uniform.
Thus in each group \(M=j\) of positive probability, \(N_{1-h}\) has
the law of \(j-N_h\).

Keep the group masses in \(P_{j,h}(z)=\E[\one_{\{M=j\}}z^{N_h}]\).
For \(0<\alpha<1\), set \(A=P_{m_0,h}(z)\), \(B=P_{m_0+1,h}(z)\).
Then \(P_h=A+B\) and \(z^{m_0+1}P_{1-h}(z^{-1})=zA+B\). Hence
\begin{equation}\label{eq:mix}
 A=\frac{z^{m_0+1}P_{1-h}(z^{-1})-P_h(z)}{z-1},\qquad B=P_h(z)-A .
\end{equation}
Values for all \(z>0\), \(z\ne1\), determine both polynomials. This works
even for \(m_0=0\) and for \(h=1/2\), when one law supplies both evaluations.
If \(\alpha=0\), there is a single group.

Set \(N_0=0\). Outside lower-endpoint coincidences, each full unit of
height adds one point per column. The remaining interval is an integer
translate of the short one. Thus, almost surely for each fixed height,
\begin{equation}\label{eq:integer}
 N_{\ell+h}=\ell M+N_h\qquad(\ell\in\Z_{\ge0},\ 0\le h<1).
\end{equation}
The separated polynomials retain the dependence of \(N_h\) on \(M\).
At integer heights the width alone supplies the law of \(\ell M\).
This proves extension and, with Lemma~\ref{lem:finite}, sufficiency in
Theorem~\ref{thm:band}. Appendix~\ref{sec:spacings} gives a complementary
description by forward spacings.

\subsection{Encoding parity in a pair of graphs}\label{sec:pair}
For each \(a>r\) we now construct two fixed profiles matching the first
\(r\) moments at every positive height. We will separate their laws at
\(h_*=1/4\). Set
\begin{equation}\label{eq:parameters}
 p=r+1\le n,\qquad K_*=2^{p-1},\qquad d=b/K_*,\qquad b=a-n+1 .
\end{equation}
For \(e=0,1\), assign the strings \(\eps\in\{0,1\}^p\) with bit sum
\(e\bmod 2\) bijectively to \(J_s=(sd,(s+1)d)\), \(0\le s<K_*\), in any order.
There are \(K_*\) strings since the last bit is forced. On \(J_s\) use the tent
\[
 t(u)=\frac{2h_*}{d}\min\{u-sd,(s+1)d-u\}.
\]
Set \(t=0\) on the rest of \([0,1]\). The string specifies one multiplier
for each of the first \(p\) columns. Shifts in the tail \([b,1)\) encode no string.
\newpage
Write \(x=j+u\) with integer \(j=\lfloor x\rfloor\), \(0\le u<1\).
Use the string assigned to the interval containing \(u\) to define
\begin{equation}\label{eq:profile}
 \psi_e(j+u)=
 \begin{cases}
 \eps_{j+1}t(u)&0\le j\le p-2,\\
 (1+\eps_p)t(u)&j=p-1,\\
 0&j\ge p .
 \end{cases}
\end{equation}
Outside the open intervals all multipliers give value zero.
The last encoded column has choices \(t,2t\) in place of \(0,t\).
Every tent vanishes at its ends, including the last end at \(b\).
At integer abscissae both one-sided limits vanish, by the zero tail
if \(b<1\) and by the last tent if \(b=1\). The limit at \(a\) is also zero.
Each graph is therefore continuous with finitely many linear pieces.

\begin{center}
\begin{minipage}{0.98\linewidth}
\centering
\begin{tikzpicture}[x=.912cm,y=.912cm,font=\footnotesize, line join=round]
\newcommand{\bandrow}[4]{%
 \begin{scope}[shift={(0,#1)}]
  \foreach \x in {0,4,8,12}{\draw[hair,densely dashed] (\x,-.06)--(\x,3.08);}
  \foreach \y in {1,2,3}{\draw[hair!65,line width=.3pt] (0,\y)--(12,\y);}
  \draw[hair] (0,0)--(12,0);
  \foreach \c [count=\j from 0] in {#4}{
    \fill[#2!15] (\j,0)--(\j+.5,\c)--(\j+1,0)--(\j+1,1)--(\j+.5,\c+1)--(\j,1)--cycle;
    \draw[#2,line width=1pt] (\j,0)--(\j+.5,\c)--(\j+1,0);
    \draw[#2,line width=.55pt] (\j,1)--(\j+.5,\c+1)--(\j+1,1);
  }
  \foreach \x in {0,12}{\draw[#2] (\x,0)--(\x,1);}
  \node[anchor=east,text=#2,font=\sffamily\bfseries\small] at (-.72,1.5) {#3};
  \foreach \y/\lab in {0/0,1/h_*,2/2h_*,3/3h_*}{\node[left,slate] at (0,\y) {\(\lab\)};}
 \end{scope}}
\bandrow{3.68}{sea}{Even}{0,0,1,1,0,1,0,1,1,2,2,1}
\bandrow{0}{clay}{Odd}{0,0,1,1,0,1,0,1,2,1,1,2}
\foreach \x/\lab in {0/0,4/1,8/2,12/3}{\node[below,slate] at (\x,-.03) {\(\lab\)};}
\node[below,slate] at (12.5,-.03) {\(x\)};
\end{tikzpicture}
\captionof{figure}{The two bands at \(a=3\), \(r=2\), \(h_*=1/4\).
The four strings, in order of increasing \(u\), are \(000,011,101,110\)
above and \(001,010,100,111\) below. The lower edges coincide on the first
two unit intervals. Their last four peaks have different orders. The shaded
regions show the interiors, with boundary lines drawn for orientation.}
\label{fig:bands}
\end{minipage}
\end{center}

\subsection{Why every low moment agrees}\label{sec:matching}
Condition on \(0<U<b\). Each \(J_s\) has probability \(1/K_*\) under this
conditioning. Within any one interval, the set where \(t(u)\le y\) has
length \(d\cdot y/h_*\) for \(0\le y\le h_*\), adding its two ends. Thus \(T=t(U)\)
is uniform on \([0,h_*]\) and independent of the assigned string. The common
vertical shift \(V\) is independent of both. Fixing \(U=u\) would fix
the value of \(T\).

Specifying any \(l<p\) bits leaves \(2^{p-l-1}\) completions in either
parity class. Each specification therefore has probability \(2^{-l}\).
For any selection of at most \(r=p-1\) columns, the joint law of their
offsets together with \(V\) agrees on both sides. This includes extra
columns with zero offset. The columns need not be independent.

At any \(h>0\), expand the \(j\)th power of the sum of the \(C_h\)'s from
Section~\ref{sec:columns}. Every product involves at most \(j\) distinct
columns, even when an index repeats. For \(1\le j\le r\) all conditional
expectations of these products agree. On \(U\ge b\) the profiles agree
column by column up to null endpoints. Averaging gives
\begin{equation}\label{eq:allmoments}
 \E[N_{\psi_0}(h)^j]=\E[N_{\psi_1}(h)^j]\qquad(h>0,\ 1\le j\le r).
\end{equation}

\newpage
\subsection{Where the distributions separate}\label{sec:pgf}
Fix \(h=h_*=1/4\). Write \(I_x=\one_{(x,x+h_*)}(V)\) and let
\(\mathcal P_e(z)=\E[z^{N_{\psi_e}(h_*)}]\), \(e\in\{0,1\}\). For \(0\le x\le2T\)
we have \(x+h_*\le3/4\), so no arc wraps around. The part outside
\(0<U<b\) cancels. Each string has unconditional weight \(b/K_*\).
In the calculation below \(T,V\) are independent uniforms on
\([0,h_*]\) and \([0,1)\), respectively. Put \(c=n-p\), \(F=I_0-I_T\)
and \(G=I_T-I_{2T}\). Subtracting the odd class from the even class gives
\begin{equation}\label{eq:factor}
\begin{aligned}
 \mathcal P_0(z)-\mathcal P_1(z)
 &=\frac b{K_*}\,\E\!\left[z^{c I_0}
 \sum_{\eps\in\{0,1\}^p}(-1)^{\sum_i\eps_i}
 \left(\prod_{i=1}^{p-1}z^{I_{\eps_i T}}\right)z^{I_{(1+\eps_p)T}}\right]\\
 &=\frac b{K_*}\,\E\!\left[z^{c I_0}
 (z^{I_0}-z^{I_T})^{p-1}(z^{I_T}-z^{I_{2T}})\right]\\
 &=\frac b{K_*}(z-1)^p\,\E\!\left[z^{c I_0} F^{p-1}G\right].
\end{aligned}
\end{equation}
The sum factors one bit at a time. The last step uses \(z^I=1+(z-1)I\)
for any indicator \(I\).

For \(T=t\in[0,h_*]\), away from endpoints, \(F\) is \(+1\) on \((0,t)\)
and \(-1\) on \((h_*,h_*+t)\). Likewise \(G\) is \(+1\) on \((t,2t)\) and
\(-1\) on \((h_*+t,h_*+2t)\). Both vanish elsewhere. Since \(p\ge2\), the
only contribution comes from \(h_*<V<2t\), where \(F=-1\), \(G=1\) and
\(I_0=0\). Every extra column thus contributes a factor of one.
\begin{center}
\begin{minipage}{.97\linewidth}
\centering
\begin{tikzpicture}[x=1.24cm,y=.73cm,font=\small]
 \fill[ink!8] (4,-.08) rectangle (6,2.28);
 \foreach \x/\lab in {0/0,3/t,4/h_*,6/2t,7/h_*+t,10/h_*+2t}{
  \draw[hair,densely dashed] (\x,-.05)--(\x,2.29);
  \node[below,slate] at (\x,-.1) {\(\lab\)};}
 \foreach \y/\lab in {1.7/F,.55/G}{
  \node[left] at (-.16,\y) {\(\lab\)};
  \draw[hair] (0,\y)--(10,\y);}
 \foreach \l/\r/\y/\col/\sign in {0/3/1.7/sea/+1,4/7/1.7/clay/-1,3/6/.55/sea/+1,7/10/.55/clay/-1}{
 \draw[\col,line width=1.4pt] (\l,\y)--(\r,\y);
 \foreach \q in {\l,\r}{\draw[draw=\col,fill=white,line width=.8pt] (\q,\y) circle (1.8pt);}
 \node[above,text=\col] at ({(\l+\r)/2},\y) {\(\sign\)};}
 \node[slate] at (10.56,.55) {\(v\)};
\end{tikzpicture}
\captionof{figure}{For \(t=3h_*/4\) the shaded interval is the only overlap.
It disappears when \(t\le h_*/2\). Endpoint values do not affect the integral.}
\label{fig:overlap}
\end{minipage}
\end{center}

\noindent
The mean overlap is \(h_*^{-1}\int_{h_*/2}^{h_*}(2t-h_*)\,dt=h_*/4=1/16\). Hence
\begin{equation}\label{eq:difference}
 \mathcal P_0(z)-\mathcal P_1(z)=(-1)^{p-1}\frac{b}{2^{p+3}}(z-1)^p .
\end{equation}
It is a nonzero polynomial since \(b>0\), although it vanishes at \(z=1\).
For each nonnegative integer \(s\), the binomial expansion gives
\[
 \Pr(N_{\psi_0}(h_*)=s)-\Pr(N_{\psi_1}(h_*)=s)
  =\begin{cases}
   (-1)^{s+1}\dfrac{b}{2^{p+3}}\binom ps & 0\le s\le p,\\[3pt]
   0 & s>p .
  \end{cases}
\]
The empty-band probability is smaller on the even side. Consequently
\begin{equation}\label{eq:tv}
 \TV\bigl(\Law(N_{\psi_0}(h_*)),\Law(N_{\psi_1}(h_*))\bigr)
 =\frac12\sum_{s=0}^p\frac{b}{2^{p+3}}\binom ps=\frac b{16}>0 .
\end{equation}
This proves necessity in Theorem~\ref{thm:band}, including \(r=1\), for
which the exponent of \(F\) is one.\hfill\(\square\)

\newpage
\subsection{Width three, computed directly}\label{sec:three}
Take \(a=3\) and \(r=2\). Now \(p=n=3\), \(b=1\), and the two graphs
are those in Figure~\ref{fig:bands}. We compute the individual laws at
\(h_*=1/4\) without using the difference formula. Write \(N=N_\psi(h_*)\).
For a fixed string the three starting points of the arcs are
\(\eps_1 T,\eps_2 T,(1+\eps_3)T\). For any two or three arcs let \(q\)
be the largest coefficient of \(T\) minus the smallest. The common length
is \((h_*-qT)_+\). Averaging over \(T\) gives
\[
 D_q=\frac1{h_*}\int_0^{h_*}(h_*-qt)_+\,dt,\qquad
 (D_0,D_1,D_2)=\frac1{16}(4,2,1).
\]
Summing the three pairwise lengths gives the conditional expectation of
\(\binom N2\). The triple length gives that of \(\binom N3\).
For instance, the coefficients \((0,1,2)\) give \(2D_1+D_2\) and \(D_2\).
\begin{center}
\begin{minipage}{.97\linewidth}
\centering
\captionof{table}{Overlap calculation by sorted coefficients. Each moment
entry is conditional on one string of that type. Every string has weight \(1/4\)
within its parity class.}\label{tab:triple}
\medskip
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}llrrr@{}}
\toprule
Parity & Coefficients & Strings & \(16\,\E\binom N2\) & \(16\,\E\binom N3\)\\
\midrule
Even & \((0,0,1)\) & 1 & 8 & 2\\
     & \((0,1,2)\) & 2 & 5 & 1\\
     & \((1,1,1)\) & 1 & 12 & 4\\
\midrule
Odd  & \((0,0,2)\) & 1 & 6 & 1\\
     & \((0,1,1)\) & 2 & 8 & 2\\
     & \((1,1,2)\) & 1 & 8 & 2\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}
\noindent
Weighting the rows gives \(\E\binom N2=30/64\) on both sides, while
\(\E\binom N3\) is \(8/64\) and \(7/64\), respectively. Write
\(\pi_s=\Pr(N=s)\). Then \(\pi_3=\E\binom N3\), \(\pi_2=30/64-3\pi_3\),
\(\pi_1=3/4-2\pi_2-3\pi_3\) and \(\pi_0=1-\pi_1-\pi_2-\pi_3\). Thus
\begin{equation}\label{eq:laws}
\begin{aligned}
  (\pi_0,\pi_1,\pi_2,\pi_3)_{\rm even}&=(38,12,6,8)/64,\\
  (\pi_0,\pi_1,\pi_2,\pi_3)_{\rm odd} &=(39,9,9,7)/64 .
\end{aligned}
\end{equation}
Both means are \(3/4\) and both variances are
\(2(30/64)+3/4-(3/4)^2=9/8\). Subtracting the odd law from the even law gives
\((-1,3,-3,1)/64\), with an empty-band difference of \(-1/64\)
and total variation \(1/16\), as predicted by \eqref{eq:difference}.

\lead{The same profiles at half height}
Now change the height to \(1/2\), keeping \(T\) uniform on \([0,1/4]\).
For spread \(q\in\{0,1,2\}\), all three arcs intersect in length
\(1/2-qT\) up to null endpoints. The mean length is \(1/2-q/8\).
The spreads in the table have weighted sum \(1+2\cdot2+0=5\) for the
even class and \(2+2\cdot1+1=5\) for the odd class, before division by
four. Both triple probabilities are \(11/32\). Complementation with
\(M=3\) makes both vectors symmetric, so both are
\begin{equation}\label{eq:half}
 (\pi_0,\pi_1,\pi_2,\pi_3)=(11,5,5,11)/32\qquad(h=1/2).
\end{equation}
Thus the separating height in \eqref{eq:difference} matters.
\lead{Approaching an integer width}
For \(a>r\), the fraction of horizontal shifts used for the construction
is \(b\). At an integer \(L\) this fraction is one. At \(L-\eta\) and \(L+\eta\)
it is \(1-\eta\) and \(\eta\), respectively, for \(0<\eta<1\) whenever the
width is admissible. Thus the gap in \eqref{eq:tv} can be small just above
an integer. The construction is chosen separately for each width.

\newpage
\section{Local realization in convex polygons}\label{sec:geometry}
To prove necessity for the full convex class we work inside a smaller one.
Call the pair \((K,s)\) \emph{one-row} if
\[
 s=0,\qquad \max_{(x,y)\in K}y-\min_{(x,y)\in K}y\le1 .
\]
This bounds the total vertical span. The general bound \(w(x)\le1\)
on individual sections leaves the span unrestricted. Let \(L(y)\) be the
horizontal chord length in \(K\), zero outside its projection, and put
\(F(t)=|\{y:L(y)>t\}|\) for \(t\ge0\). For integers \(d\ge0\) write
\(S_d(h)=\E(N_h-d)_+\), where \(x_+=\max(x,0)\).

\begin{lemma}[One row]\label{lem:row}
For a one-row polygon, \(0<h\le1\) and \(0\le d<n\),
\begin{equation}\label{eq:row}
\begin{aligned}
 S_d(h)/h&=|K\cap(K-(d,0))|=\int_0^{a-d}|J(x)\cap J(x+d)|\,dx\\
         &=\int_{\R}(L(y)-d)_+\,dy=\int_d^\infty F(t)\,dt .
\end{aligned}
\end{equation}
For \(d\ge n\) we have \(S_d=0\). The generating polynomial satisfies
\begin{equation}\label{eq:rowpoly}
\begin{aligned}
 P_h(z)&=1+(z-1)S_0(h)+(z-1)^2\sum_{d=1}^{n-1}S_d(h)z^{d-1}\\
       &=1+h(P_1(z)-1).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
At most one horizontal lattice row meets the interior. On that row the
points are consecutive by convexity. Hence \((N_h-d)_+\) counts starting
points with their translate by \((d,0)\) also inside. For \(d=0\) this just
counts points. Integrate the starting point as in \eqref{eq:area}.
Undoing the vertical scaling leaves a factor \(h\), since the displacement
is horizontal. Vertical and horizontal slicing now give the two integrals
in \eqref{eq:row}. Integrating \(\one_{\{d<t<L(y)\}}\) in both orders
gives the last expression. Equivalently an interval of length \(L\) contains
\(\lfloor L\rfloor\) points plus one with probability \(\{L\}\), by uniform
translation. The hinge at integer \(d\) is linear between adjacent integers.

For \(k\ge1\),
\(\Pr(N_h\ge k)=S_{k-1}-S_k=h\int_{k-1}^k F(t)\,dt\).
Take expectations in \(z^l=1+(z-1)\sum_{k=1}^l z^{k-1}\) at \(l=N_h\)
and collect adjacent differences. This proves the first line of
\eqref{eq:rowpoly} for any such finite support. The second line uses
\eqref{eq:row} at \(h\) and at \(1\).
\end{proof}

For instance, take \(0\le x\le2\), \(2x\le y\le2x+1\) and \(s=0\).
Every horizontal chord has length at most \(1/2\). At \(h=1/2\) the two
column arcs coincide, giving \(S_1=1/2\). At \(h=1/4\) they are disjoint.
Also, for \(K=[0,2]\times[0,1]\) with \(s=1/2\), the two arcs give
\(P_{1/2}=z\) and \(P_1=z^2\). Each omitted hypothesis can therefore matter.

\newpage
\subsection{Independent changes of the overlap areas}\label{sec:local}
The vertical X-ray is the function \(x\mapsto w(x)\). Moving both ends
of each vertical chord together preserves it. For each integer \(1\le d<n\),
we arrange that the change in overlap area at displacement \((d,0)\)
is linear in \(u_d\) alone.

\begin{theorem}[Local realization]\label{thm:local}
For each \(a>1\) there exists a vertical X-ray \(w\) and a family of
centrally symmetric one-row polygons \(K_{\bfu}\) with this same \(w\),
common area, total vertical span one and \(\max w=1\). Put
\begin{equation}\label{eq:scale}
 A=a/2,\qquad \tau=b/4,\qquad \lambda=1/(8a^2),\qquad
 \delta=\lambda\tau^3/16 .
\end{equation}
For every vector \(\bfu=(u_1,\ldots,u_{n-1})\) with \(|u_d|\le\delta\),
simultaneously for \(0<h\le1\), the changes from \(K_{\zero}\) are
\begin{equation}\label{eq:local}
 \Delta S_0(h)=0,\qquad\Delta S_d(h)=2hu_d\quad(1\le d<n).
\end{equation}
At each such height the set of probability vectors contains a relatively open
set in the affine space of fixed mass and mean.
\end{theorem}

\begin{proof}
\textit{Knots and perturbations.}
For \(1\le d<n\) put \(p_d=A-d/2\) and \(I_d=[p_d-\tau/2,p_d+\tau/2]\).
The leftmost endpoint is \((b-\tau)/2=3\tau/2\). The gap from the rightmost interval to \(A\) is
\((1-\tau)/2>\tau\), and consecutive intervals are separated by
\(1/2-\tau\ge\tau\). Use as knots \(0,A,a\), the two endpoints and center
of each \(I_d\), and their reflections in \(A\). The \(6n-3\) knots are
at least \(\tau/2\) apart, including when \(n=2\).

Let \(F_0\) linearly interpolate the knot values of the quadratic
\begin{equation}\label{eq:quad}
 Q(x)=\tfrac12-\lambda(x-A)^2+\lambda\tau(x-A).
\end{equation}
On \(I_d\) let \(g\) be linear on each half with values \(0,2u_d/\tau,0\)
at its three knots. Extend by \(g(a-x)=-g(x)\) to the reflected intervals
and by zero elsewhere. Then \(\int_{I_d}g=u_d\). Set \(f=F_0+g\) and take
\begin{equation}\label{eq:polygon}
 K_{\bfu}=\{(x,y):0\le x\le a,\ -f(a-x)\le y\le f(x)\},\qquad s=0 .
\end{equation}

\textit{Shape constraints.}
For three consecutive knots \(x<y<z\), the left slope of \(F_0\) minus
the right slope at \(y\) is \(\lambda(z-x)\ge\lambda\tau\). Every slope
of \(g\) has magnitude at most \(4\delta/\tau^2=\lambda\tau/4\).
Thus the drop for \(f\) is at least \(\lambda\tau/2\). Also
\(|x-A|\le a/2\) and \(\tau\le a/4\) give \(Q\ge1/2-3/64\), while
\(|g|\le\lambda\tau^2/8\le1/1024\). Hence \(f\) is positive and concave.

The knots adjacent to \(A\) have \(g=0\) and are farther than \(\tau\)
from \(A\). Their values are strictly below \(f(A)=1/2\), which is
therefore the maximum of the interpolant.

\begin{center}
\begin{minipage}{.99\linewidth}\centering
\begin{tikzpicture}[x=4.46cm,y=.81cm,font=\footnotesize]
\fill[sea!10] (0,-1.04) rectangle (1.125,1.04);
\fill[sea!10] (2.125,-1.04) rectangle (3,1.04);
\draw[hair] (0,0)--(3,0);
\draw[slate,dashed] (1.5,-1.03)--(1.5,1.04);
\foreach \x in {1.125,2.125}{\draw[sea,densely dashed] (\x,-1.03)--(\x,1.04);}
\draw[ink,thick,line join=round] (0,0)--(.375,0)--(.5,-.5)--(.625,0)--(.875,0)--(1,1)--(1.125,0)--(1.875,0)--(2,-1)--(2.125,0)--(2.375,0)--(2.5,.5)--(2.625,0)--(3,0);
\foreach \x/\lab in {0/0,.5/p_2,1.125/r_1,1.5/A,2.125/r_1+1,2.5/a-p_2,3/a}{
 \node[below,slate] at (\x,-1.03) {\(\lab\)};}
\foreach \x/\lab in {.5/u_2,1/u_1,2/-u_1,2.5/-u_2}{
 \node[above,ink] at (\x,1.01) {\(\lab\)};}
\end{tikzpicture}
\captionof{figure}{The odd displacement \(g\) at width \(3\), in units of
\(2\delta/\tau\), for \(u_1=\delta,\ u_2=-\delta/2\). Labels above are
signed areas in original units. For \(d=1\) the shaded integration ranges
in \eqref{eq:switch} pick up \(u_2+u_1-u_2=u_1\).}\label{fig:local}
\end{minipage}
\end{center}

\newpage
The lower graph is convex. The polygon has interior, center of symmetry
\((A,0)\) and total height one. The length \(f(x)+f(a-x)\) is independent
of \(\bfu\) by oddness. At the knots it is \(1-2\lambda(x-A)^2\), with
linear interpolation between them. This proves the asserted properties
of \(w\) and area.

\textit{The switching point.}
Fix \(d\) and put \(r_d=p_d+\tau/2\).
Since \(a-d\ge b=4\tau\), we have \(0<r_d<a-d\).
The points \(r_d,r_d+d\) are the \emph{right} endpoints of \(I_d\)
and its reflection. In particular
\[
 a-(r_d+d)=p_d-\tau/2 .
\]
Both are unperturbed knots equidistant from \(A+\tau/2\), the axis of
\(Q\). Hence \(f(r_d)=f(r_d+d)\). We only used the quadratic at two knots.
The function \(f(x+d)-f(x)\) is nonincreasing, by integrating the
nonincreasing slope over a moving interval of length \(d\). Thus
\begin{equation}\label{eq:switch}
 \int_0^{a-d}\min\{f(x),f(x+d)\}\,dx
 =\int_0^{r_d}f(x)\,dx+\int_{r_d+d}^{a} f(x)\,dx .
\end{equation}
The choice of branch on any interval of equality is immaterial.

Both sections straddle zero. The lower half of their intersection has
the same integral as the upper half by \(x\mapsto a-d-x\).
Write \(G(x)=\int_0^x g(t)\,dt\). Oddness about \(A\) gives \(G(a)=0\)
and \(G(a-x)=G(x)\). The change in \eqref{eq:switch} is exactly
\begin{equation}\label{eq:cancel}
 G(r_d)-G(r_d+d)=G(p_d+\tau/2)-G(p_d-\tau/2)=u_d .
\end{equation}
All other perturbations cancel. Doubling and using \eqref{eq:row}
proves \eqref{eq:local}. As \(\bfu\) varies, the range of
\((S_1(h),\ldots,S_{n-1}(h))/h\) contains a box of side \(4\delta\).
For each fixed \(0<h\le1\), \eqref{eq:rowpoly} and \eqref{eq:local} send the
\(u_d\)-coordinate directions to \(2h(z-1)^2z^{d-1}\), \(1\le d<n\).
These form a basis of
\(\{q\in\R[z]_{\le n}:q(1)=q'(1)=0\}=(z-1)^2\R[z]_{\le n-2}\).
Thus the interior of the parameter box maps to a relatively open neighborhood
of the baseline law in the affine space of coefficient vectors with fixed mass and mean.
\end{proof}

\subsection{A direction invisible to lower moments}\label{sec:threshold}
\begin{proof}[Proof of Theorem~\ref{thm:cv}]
Lemma~\ref{lem:finite} proves sufficiency and covers \(a\le1\). For \(a>1\)
take \(B_*=\max_{1\le d<n}\binom{n-2}{d-1}\) and set
\begin{equation}\label{eq:direction}
 \varepsilon=\delta/B_*,\qquad
 u_d=\varepsilon(-1)^{n-1-d}\binom{n-2}{d-1}.
\end{equation}
Then \(|u_d|\le\delta\), also for \(n=2\) when \(u_1=\varepsilon\).
Subtracting the baseline, \eqref{eq:rowpoly} and \eqref{eq:local} give
\begin{equation}\label{eq:threshold}
 \Delta P_h(z)=2h(z-1)^2\sum_{d=1}^{n-1}u_dz^{d-1}
              =2h\varepsilon(z-1)^n \qquad(0<h\le1).
\end{equation}
Differentiating at \(1\) gives equal factorial moments of orders below
\(n\), hence equal raw moments of those orders. The leading coefficient of
the falling factorial is one, so
\begin{equation}\label{eq:nth}
 \Delta\E N_h^n=2h\varepsilon n!,\qquad
 \Delta\Pr(N_h=k)=2h\varepsilon(-1)^{n-k}\binom nk,\qquad
 \TV=2^nh\varepsilon .
\end{equation}
Here total variation is half the sum of the absolute differences. In particular
the \(n\)-point probability increases by \(2h\varepsilon>0\) throughout
\(0<h\le1\), for this single fixed pair. Every \(r<n\) therefore fails.
\end{proof}

\newpage
The construction selects \(w\) for each width. It gives local freedom
under the stated constraints, without prescribing \(w\) arbitrarily or
realizing the entire probability simplex. At an integer width we have \(b=1\)
in \eqref{eq:scale}, whereas just above an integer \(b\) is small. There is
no claim of uniform separation. For rational \(a\) the two polygons from
\eqref{eq:direction} have rational vertices by the displayed formulas.

\subsection{Width three with two parallelograms}\label{sec:wthree}
A smaller example makes the contrast with Section~\ref{sec:three} visible.
Use \(s=0\) on both sides. Let \(X\) and \(Y\) be spanned at the origin by
\[
 X:\quad (2,0),\ (1,1/2),\qquad
 Y:\quad (3,3/8),\ (0,1/3).
\]
Each determinant is one. The total heights are \(1/2\) and \(17/24\).
After scaling, the lower edge of \(Y\) has slope \(h/8\).
\begin{center}
\begin{minipage}{.99\linewidth}
\centering
\begin{tikzpicture}[x=2.02cm,y=2.02cm,font=\footnotesize]
 \foreach \x/\name/\col in {0/X/sea,3.66/Y/clay}{
 \begin{scope}[shift={(\x,0)}]
  \foreach \i in {0,1,2,3}{
    \draw[hair,densely dashed] (\i,0)--(\i,.52);
    \node[below,slate] at (\i,0) {\(\i\)};}
  \draw[slate,->] (-.08,0)--(3.18,0) node[below] {\(x\)};
  \draw[slate,->] (0,-.03)--(0,.57) node[left] {\(y\)};
  \draw[hair] (0,.25)--(3,.25);
  \node[left,slate] at (0,.25) {\(1/4\)};
  \node[anchor=west,\col] at (.26,.475) {\bfseries\(\name\)};
  \ifdim\x pt=0pt
   \draw[draw=sea,fill=sea!16,line width=.9pt] (0,0)--(2,0)--(3,.25)--(1,.25)--cycle;
  \else
   \draw[draw=clay,fill=clay!16,line width=.9pt] (0,0)--(3,{3/16})--(3,{17/48})--(0,{1/6})--cycle;
  \fi
 \end{scope}}
\end{tikzpicture}
\captionof{figure}{The images of \(X\) (left) and \(Y\) (right) at
\(h=1/2\), on the same scale. A row in the left interior spans exactly two
units. On the right a row can span more than two.}\label{fig:wthree}
\end{minipage}
\end{center}

For \(0<h\le1\), \(X\) gives two points almost surely conditional on
\(0<V<h/2\), and otherwise zero. For \(Y\), given \(U\), the three
arcs start at \(h(U+i)/8\) for \(i=0,1,2\), each of length \(h/3\).
None wraps. Pair overlaps sum to \(2h(1/3-1/8)+h(1/3-1/4)=h/2\).
The triple overlap is \(h/12\). Substituting in \eqref{eq:bin} gives
\begin{equation}\label{eq:wthree}
 \begin{aligned}
 \boldsymbol\pi_X&=(1-h/2,0,h/2,0),\\
 \boldsymbol\pi_Y&=(1-7h/12,h/4,h/4,h/12),\qquad P_Y-P_X=h(z-1)^3/12 .
 \end{aligned}
\end{equation}
Both means are \(h\), both variances \(2h-h^2\), and \(\TV=h/3\).
At \(h=1/2\) the three-point probabilities are \(0\) and \(1/24\).
At \(h=1/4\) the absolute gap at zero is \(1/48\), compared with
\(1/64\) in \eqref{eq:laws}. These parallelograms illustrate the order
bound separately from the common-X-ray construction.
\lead{A second calculation by horizontal slicing}
At unscaled height \(y\) the horizontal section of \(X\) is
\([2y,2y+2]\) for \(0\le y\le1/2\). For \(Y\) it is
\([0,3]\cap[8y-8/3,8y]\) for \(0\le y\le17/24\).
Its length increases with slope \(8\) up to \(8/3\), stays there
from \(y=1/3\) to \(3/8\), then decreases with slope \(-8\) to zero.
The two ramps and the plateau give, by \eqref{eq:row},
\[
 S_d^X/h=(2-d)_+/2,\qquad
 S_d^Y/h=(8/3-d)_+^2/8+(8/3-d)_+/24 .
\]
At \(d=0,1,2\) the vectors are \((1,1/2,0)\) and
\((1,5/12,1/12)\), respectively. In \eqref{eq:rowpoly} the opposite
changes of size \(h/12\) in the last two coordinates give precisely
the cubic in \eqref{eq:wthree}. The third raw moment increases by \(h/2\).

\newpage

\section{Beyond a finite observation window}\label{sec:extension}
Both constructions for Theorem~\ref{thm:extend} use the same idea with the
roles of the axes exchanged. Keep the count at most one throughout the
observation window. The area then determines the entire law. At the
target height, arrange for just one of the two polygons to admit a pair.

For two intervals of length \(l<1\) on lines with a common uniform
phase, let \(\rho\in[0,1)\) be the difference of their starts modulo one.
The probability of hitting both is
\begin{equation}\label{eq:arcpair}
 (l-\rho)_+ + (l-1+\rho)_+ .
\end{equation}
Rotate the first arc to \((0,l)\) and intersect the second arc and its
translate by \(-1\) with it. For two rows this uses \(U\) given \(V\).
For two columns it uses \(V\) given \(U\).

\subsection{Two rows at a prescribed height}\label{sec:rows}
Fix \(a>0\) and \(1\le B<H\). Take zero outer slopes. For \(0<c\le a\)
and \(0<T\le1\), define the closed parallelogram
\begin{equation}\label{eq:rowpair}
 R(c,T)=\{(x,y):0\le y\le T,\ (a-c)y/T\le x\le(a-c)y/T+c\}.
\end{equation}
Its horizontal projection is \([0,a]\), its vertical sections have length
at most \(T\) and its area is \(cT>0\). Write
\begin{equation}\label{eq:chooseA}
\begin{aligned}
 m&=n-1,\quad t=(a-m)/2,\quad u=\min\{t/(m+1),H/B-1\},\quad q=1+u,\\
 K_1&=R(tq,1/H),\qquad K_2=R(t,q/H).
\end{aligned}
\end{equation}
Here \(0<u\le t\le1/2\), \(tq\le3t/2<2t\le a\),
\(tq\le3/4\) and \(1/H<q/H\le1/B\le1\). Both polygons have area
\(tq/H\). At \(0<h\le B\) the deformed vertical span is at most one
and every row has length less than one. Both laws are therefore
\(\operatorname{Bernoulli}(htq/H)\).

At \(H\) the first polygon still holds at most one point. In the second,
exactly the shifts \(0<V<u\), up to endpoints, give two rows \(V,V+1\).
Their left endpoints differ by
\[
 (a-t)/q=m+r_A,\qquad r_A=(t-mu)/q .
\]
Since \(mu\le mt/(m+1)<t\) and \(q>1\), we have \(0<r_A<t\),
\(r_A+t<2t\le1\). By \eqref{eq:arcpair} the conditional probability
of hitting both rows is \(t-r_A\). Hence
\begin{equation}\label{eq:A}
 \Pr_2(N_H=2)-\Pr_1(N_H=2)=u(t-r_A)=\frac{(m+t)u^2}{1+u}>0 .
\end{equation}
This covers \(m=0\) as well as integer widths where \(t=1/2\).
In particular \(B=1\) disproves universal extension at every width.

\newpage
\begingroup\setlength{\parskip}{1pt}
\subsection{The boundary at width one}\label{sec:narrow}
For \(0<a\le1\) there is at most one candidate column. Set \(W=w(U)\)
on \(0<U<a\) and zero outside, including any missing column.
Given \(U\), put \(j=\lfloor hW\rfloor\), \(\theta=hW-j\). The common
vertical phase is uniform, so counting full periods and a residual arc gives
\begin{equation}\label{eq:round}
 \Law(N_h\mid U)=(1-\theta)\delta_j+\theta\delta_{j+1}.
\end{equation}
Here \(\delta_x\) denotes unit mass. Thus \(\mathcal D(I_0)\) is equivalent
to equal means of \(W\), since the law there is Bernoulli with parameter
\(h\E W\). Equality in distribution of \(W\) suffices for \(\mathcal D(I_+)\).

It is also necessary. The function \(x\mapsto(x-1)_+\) is affine on
each interval between consecutive integers. Equation~\eqref{eq:round}
gives \(\E(N_h-1)_+=\E(hW-1)_+\). Thus all heights determine
\begin{equation}\label{eq:stop}
 C(z)=z\E(N_{1/z}-1)_+=\E(W-z)_+,\qquad
 C'_+(z)=-\Pr(W>z)\quad(z>0).
\end{equation}
Right difference quotients of the integrand are bounded by one in
absolute value. Dominated convergence proves the derivative formula.
The zero atom is \(1-\lim_{z\downarrow0}\Pr(W>z)\).
Equal section functions in particular suffice at these widths.

\subsection{Coincident phases with equal section lengths}\label{sec:wide}
Now \(a>1\), \(m=n-1\ge1\). For the given \(B,H\), take \(s_1=s_2=0\)
and the parallelograms \(0\le x\le a,\ \beta_i x\le y\le\beta_i x+e\) with
\begin{equation}\label{eq:chooseAone}
 e=\min\left\{\frac1{4Hm},\frac{H-B}{2BH}\right\},\qquad
 \beta_1=\frac1{2Hm},\qquad \beta_2=\frac1{Hm}.
\end{equation}
Both have constant section length \(0<e<1\) and area \(ae\).
The effective slopes are \(h\beta_i\). For \(0<h\le B\) and each column
difference \(1\le k\le m\),
\[
 kh\beta_i\ge2he,\qquad kh\beta_i+he\le B/H+Be\le(B+H)/(2H)<1 .
\]
All arcs are pairwise disjoint by \eqref{eq:arcpair}. Both laws are
\(\operatorname{Bernoulli}(hae)\). At \(H\) the lower bound still holds,
and \(mH\beta_1+He\le1/2+1/(4m)\le3/4\). In the second polygon
every \(1\le k<m\) gives circular distance at least \(1/m>He\)
(an empty check if \(m=1\)). Only \(k=m\) gives equal starts. Only the
pair \(0,m\) can have this difference, present exactly for \(0<U<a-m\)
up to endpoints. The common arc has length \(He\). Therefore
\begin{equation}\label{eq:Aone}
 \Pr_2(N_H=2)-\Pr_1(N_H=2)=(a-m)He>0 .
\end{equation}
Here \(a-m=1\) for integer \(a\). This completes Theorem~\ref{thm:extend}.
\hfill\(\square\)
\vspace{-3pt}\subsection{When the effective slope stays fixed}\label{sec:positive}
Equations \eqref{eq:A} and \eqref{eq:Aone} use pairs chosen for
\((a,B,H)\) and then held fixed. They neither identify the earliest
separating height nor require one pair to separate at all \(H>B\).
In \eqref{eq:chooseAone} the length \(e\) is chosen for this purpose.
The argument gives no freedom to prescribe that length in advance.

At any width, suppose each
polygon has a horizontal lower edge at level \(c_i\) across its full width
and both have the same constant section length \(1/2\le e\le1\).
At each height translate vertically by \(-hc_i\). Uniformity of the vertical
shift preserves the marginal law, leaving an affine band with fixed slope
\(s_i\) and height \(t=eh\). If \(\mathcal D(I_0)\) holds, the variances
of the two band counts agree for \(0<t<e\), hence for \(0<t\le1/2\)
by continuity in \eqref{eq:variance}.
Appendix~\ref{sec:affine} proves that these variances suffice for extension.
This condition is sufficient. The translations can vary with \(h\).

\endgroup
\newpage
\section{Related work and limits}\label{sec:scope}
\lead{Counts and moments}
The area mean is classical \cite[Prop.~2.2]{J08}. The second identity in
\eqref{eq:area} counts pairs in physical space. Since the boundary of \(D_h\)
has area zero, we can also obtain this identity by applying
\cite[Cor.~1]{T24} to its closure. Holgate's parallelogram calculation
\cite[(1), (3)]{H90} uses lattice lines, rounding and their shared shift.
The intersection sums in \eqref{eq:bin} are standard binomial moments
\cite[\S1]{B08}. Existence for prescribed moments on the nonnegative integers
is a distinct problem \cite[p.~448, Thm.~3.1]{R04}. Here the possible nodes are
known, so interpolation is elementary. Bounded independence and parity
bias are classical \cite{R05}. For the even class see \cite[p.~62]{Lee2022}.
The aim of Sections~\ref{sec:pair}--\ref{sec:pgf} is to implement both classes continuously
for every \(a>r\) and keep a nonzero difference after averaging
over the shared shift and all extra columns.

\lead{Geometric information}
Write \(g_K(v)=|K\cap(K+v)|\). The connection of this covariogram to
parallel chords is classical \cite[author version, Eq.~(2)]{B02}. For parallelograms see
also \cite[Eq.~(2.1)]{V02}. In \eqref{eq:row} a one-row count translates
integer samples of \(g_K\) into probabilities. Moving parallel chords
at odd speeds is a known way to preserve central symmetry, as in
Meckes's SRS-movements for random polytope volumes \cite[\S2]{M03}.
In our construction \(w\) fixes even the whole vertical covariogram via
\(g_K((0,t))=\int_0^a(w(x)-|t|)_+\,dx\), by slicing each vertical interval.
The point of Theorem~\ref{thm:local} is the exact diagonal response
\eqref{eq:cancel} at \emph{all} relevant horizontal integers with a common
vertical X-ray. Equation~\eqref{eq:threshold} is its binomial application.

The full planar covariogram determines a convex body up to translation
and point reflection \cite[Thm.~1.1]{AB09}. Even equality of difference
bodies and of covariograms near zero can leave other data undetermined
\cite[Thm.~5(V)]{AB07}. Reconstruction using four suitable X-ray directions
\cite[Thm.~4.6]{GK06} or increasing sets of noisy covariogram samples
\cite[Thm.~4.10]{BGK10} concerns richer observations. Our construction
preserves one entire X-ray while controlling a finite list of other measurements.


\lead{Extension and packing}
The Bernoulli window in Section~\ref{sec:extension} uses lattice packing.
Two distinct interior points with integer difference give a nonzero
lattice vector in the interior of the difference body. For the packing
formulation see \cite[p.~2]{P20}. The constructions specify the width,
the window and the later height simultaneously. Beyond width one the
stronger example also preserves the section length. The two constructions
express the same obstruction.

\lead{Which data are observed}
Freyer and Hofst\"atter \cite[Thm.~A]{F26} retain every translation label
and count boundary points of closed bodies. Their ensuing rectangle example
uses different widths and shows why almost-everywhere agreement need not
suffice there. Here the labels are integrated out. Tokmachev's covariance formula for
integer polygons and distribution formula for integer triangles with coprime
affine side lengths \cite[Thms.~2--3]{T24}, together with his scaling formula
for positive integer dilations of integer polygons \cite[Cor.~1]{T25},
rely on arithmetic restrictions absent from continuous vertical scaling.

\lead{Scope}
Our data involve a continuum of heights at a fixed known width.
No result recovers the polygon, gives a minimum finite sampling scheme,
or controls noise, precision or computational cost. Vertex restrictions
under the one-row hypothesis pose a separate problem. We make no
claim of priority.
\newpage

\appendix
\section{Forward spacings for fixed profiles}\label{sec:spacings}
In the fixed-profile model write \(p_j=\Pr(M=j)\). When \(M(u)=j>0\), sort the \(j\) starting phases \(\{\psi(u+c)\}\), \(c=0,\ldots,j-1\), in \([0,1)\), retaining repetitions,
as \(\xi_1\le\cdots\le\xi_j\). Extend the sequence in both directions by
\(\xi_{i+j}=\xi_i+1\). For \(j\ge2\) and \(1\le k<j\), define
\begin{equation}\label{eq:mu}
 \mu_{j,k}=\int_{\{u:M(u)=j\}}\sum_{i=1}^j
             \delta_{\xi_{i+k}-\xi_i}\,du .
\end{equation}
Here \(\delta_x\) is unit mass at \(x\). The measure has mass \(jp_j\) on
\([0,1]\) and records the forward distance to the \(k\)th successor.
Keep the full distance, including \(1\). If all phases coincide, \(j-k\)
distances are zero and \(k\) are one. Reordering labels within a tie has no effect.
The integral in \eqref{eq:mu} includes the weight of the column group.
It is well defined even for a group of probability zero.

\begin{proposition}\label{prop:arc}
For two profiles of the same width, the following are equivalent.
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
 \item[(i)] Their count laws agree at each height \(h>0\).
 \item[(ii)] Their count laws agree at each height \(0<h<1\).
 \item[(iii)] Their measures \(\mu_{j,k}\) agree for every \(j\ge2,\ 1\le k<j\).
\end{enumerate}
\end{proposition}
\begin{proof}
For \(0<h<1\) the hit condition in column \(0\le c<j\) is
\[
 v-h<\psi(u+c)-q<v
 \qquad\text{for some }q\in\Z.
\]
Thus the lifted terms in the \emph{same real interval}
\((v-h,v)\) have consecutive indices. If there are \(l\) terms, exactly
\((l-k)_+\) starting indices have their \(k\)th successor there as well,
where \(x_+=\max(x,0)\). For \(1\le i\le j\) the pair translated by a
common integer \(q\) is included precisely when
\(\xi_{i+k}+q<v<\xi_i+q+h\). Summing its lengths inside \([0,1)\) over
all \(q\) gives \((h-\xi_{i+k}+\xi_i)_+\). Summing in \(i\) and integrating
in \(u\) yields
\begin{equation}\label{eq:window}
 L_{j,k}(h):=\E[\one_{\{M=j\}}(N_h-k)_+]
           =\int_{[0,1]}(h-x)_+\,d\mu_{j,k}(x).
\end{equation}
For \(j\ge1\) set \(L_{j,0}=jp_jh\), since each column is hit with
probability \(h\), and \(L_{j,j}=L_{j,j+1}=0\). For \(1\le s\le j\),
\begin{equation}\label{eq:second}
 \Pr(M=j,N_h=s)=L_{j,s-1}-2L_{j,s}+L_{j,s+1}.
\end{equation}
The same second difference of \((x-s)_+\) in the integer \(s\) is
\(\one_{\{x=s\}}\) for integer \(x\). Subtract the positive-count masses
from \(p_j\) for the zero count. No intermediate measure is needed if \(j=1\),
and \(M=0\) contributes only mass \(p_0\) at zero. Thus (iii) gives (i)
by \eqref{eq:integer}. Clearly (i) gives (ii).

Finally, (ii) determines each part by Section~\ref{sec:columns}, hence
each \(L_{j,k}\). Extend it by zero at \(h=0\). The right difference quotients
of the kernel in \eqref{eq:window} lie in \([0,1]\) and tend to
\(\one_{\{x\le h\}}\). Dominated convergence gives
\[
 L'_{j,k,+}(h)=\mu_{j,k}([0,h])\quad(0\le h<1),\qquad
 \mu_{j,k}(\{1\})=jp_j-\lim_{h\uparrow1}L'_{j,k,+}(h).
\]
This recovers the atom at zero, the measure between the endpoints and the
atom at one. No division by a zero group mass is required. This proves (iii).
\end{proof}

\newpage
\small
\subsection*{The classical formula and coincident points}
For fixed \(u\) and \(j\) distinct phases, a uniform origin makes their
periodic extension a stationary simple point process of intensity \(j\).
It is orderly (the minimum gap is positive), with points extending
in both directions. Its Palm law, seen from a typical point, picks each
label with probability \(1/j\) since every period has one copy of each.
Let \(T_k\) be the distance to the \(k\)th successor.
Summing the Palm--Khintchine formula in Whitt and You \cite[Thm.~2.1, (13)--(14)]{R01}
for \(\Pr(N_h>q\mid U=u)\) over \(q=0,\ldots,k-1\) gives
\[
 \E[\min(N_h,k)\mid U=u]=j\int_0^h\Pr^0(T_k>t)\,dt .
\]
The source formulas are (2.9)--(2.10) in the authors' manuscript. Subtract from \(jh\)
to obtain \(j\E^0(h-T_k)_+\), the conditional version of \eqref{eq:window}.
For count--spacing background see \cite[(1.4)--(1.5)]{R02}.

For ties, replace \(\xi_i\) by \((1-\eta)\xi_i+\eta i/(j+1)\)
for \(0<\eta<1\), and extend periodically. The ordered lifts converge,
and counts converge off the finite set of endpoint phases for fixed \(u,h\).
Bounded convergence in the shift and then in \(u\) gives the same identity.
This limiting step handles multiplicities separately. The separation
of column groups in \eqref{eq:mix} is a further algebraic step.

\normalsize
\setlength{\parskip}{1pt}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}
\section{The fixed-slope implication}\label{sec:affine}
In Section~\ref{sec:positive}, let \(N_s(t)\) count points in
\(0<x<a,\ sx<y<sx+t\). Write \(\|x\|\) for distance to the nearest integer.
For \(a\le1\)
use \eqref{eq:round}. Otherwise a difference \(k\) between columns occurs
on average \(\E(M-k)_+=(a-k)_+\) times by \eqref{eq:columns}.
Using \eqref{eq:arcpair} with \(0<t\le1/2\), we have
\begin{equation}\label{eq:variance}
 \operatorname{Var} N_s(t)=at-(at)^2+
 2\sum_{1\le k<a}(a-k)(t-\|ks\|)_+ .
\end{equation}
This is continuous through \(1/2\). Right slopes of the hinge sum
recover the cumulative masses of \(\sum_{1\le k<a}(a-k)\delta_{\|ks\|}\)
on \([0,1/2)\), including zero. The known total gives the atom at \(1/2\).
Place each mass at both signs on the circle, counting coincidences twice,
and add \(a\) at zero. Thus the variance data determine
\begin{equation}\label{eq:circle}
 W_s=\sum_{k\in\Z}(a-|k|)_+\,\delta_{ks\bmod1}.
\end{equation}
Since \(a>1\), the subgroup generated by its support is precisely that
generated by \(s\) modulo one, without taking closure.
For equal measures these groups agree. With an irrational generator
each generator is an integer multiple of the other modulo one. The product
of the multipliers is one, hence the slopes agree up to sign modulo one.
A rational generator gives a finite group whose order is its reduced
denominator \(Q\), common to both slopes.

Set \(L=\lfloor a/Q\rfloor\) and \(c=a-LQ\), so \(0\le c<Q\).
For \(1\le j<Q\) the mass at \(js\bmod1\)
comes from positive indices \(j+iQ\) and negative indices \(-(Q-j+iQ)\).
The pairs for \(i=0,\ldots,L-1\) contribute
\(2La-QL^2=L^2Q+2Lc\). Adding the terms at \(i=L\) gives
\begin{equation}\label{eq:mass}
 W_s(\{js\bmod1\})=L^2Q+2Lc+(c-j)_++(c-Q+j)_+ .
\end{equation}
For \(1<c<Q-1\) the last two terms sum to \(c-1\) at \(j=1,Q-1\).
Elsewhere their sum is at most \(\max(0,c-2,2c-Q)<c-1\).
Maximizing away from zero recovers the slope up to sign.
Otherwise \(|a-NQ|\le1\) for some positive integer \(N\), since \(a>1\).
This includes \(Q=1,2\).

Given \(U\), subtract \(sU\) from the uniform vertical phase modulo one.
The multiset of starts is \(0,s,\ldots,(M-1)s\) modulo one.
For opposite signs, reversing the order gives a rotation.
In the remaining rational case \(M\) is one of \(NQ,NQ\pm1\).
For \(NQ\) columns each grid phase \(j/Q\) occurs \(N\) times.
One extra column adds zero, and one fewer removes \(-s\bmod1\).
The grid rotation sending the missing point to its counterpart preserves
the whole grid. Thus the multisets agree up to a rotation for each possible
column count. Uniformity absorbs the rotation, giving equal marginal
laws at every \(t>0\), as required.

\newpage

\setlength{\parskip}{2pt}

\clearpage
\normalsize
\begingroup
\setlength{\parindent}{0pt}
\setlength{\parskip}{5pt}
\phantomsection
\pdfbookmark[1]{Author declarations}{author-declarations}
{\sffamily\bfseries\fontsize{18}{22}\selectfont\color{ink}Author declarations\par}
\vspace{3pt}
\newcommand{\dheading}[1]{\par\addvspace{10pt}{\sffamily\large\bfseries\color{sea}#1\par}\nopagebreak}
\dheading{Author contribution}
H.\ Matsunami, the sole author, formulated the research question, set the
direction of the investigation, and selected the findings for inclusion.
The author commissioned and coordinated separate AI-assisted checks and
directed the preparation of the manuscript.

\dheading{Use of artificial intelligence}
Generative AI contributed substantially to the mathematics and the writing.
The author used OpenAI's ChatGPT and Codex, and Google's Gemini for separate mathematical and literature audits.
The author recalls using GPT-6.3 Astra Pro in ChatGPT for much of the research.
The available records identify the GPT-6 family for multiple stages and
GPT-6.2 for a separate reconstruction of literature notes. They do not
identify the exact model variant or reasoning setting for every session.

AI assistance included mathematical exploration, formulation of conjectures
and theorem statements, development and revision of proofs, searches for
counterexamples, numerical checks, and the writing and testing of verification
code. It also covered comparisons with prior work, drafting and editing the
English manuscript, preparing figures, typesetting, and translation for
the author's internal review.
The checks included the width-three examples for fixed profiles and convex
deformations. Such finite calculations test particular cases of the arguments.

AI also assisted with Lean formalization. All three fixed-profile clauses of
Theorem~1 have been formalized in Lean~4 and passed a separate AI-assisted
formal audit. The formalization
does not certify the convex-model theorems or the remainder of this paper. Some finite checks, including the
absolute probability vectors of the illustrative width-three construction
from the actual geometry, are outside the formalized scope. The formal audit
used the same Lean kernel and prebuilt dependency artifacts. No new clean
dependency build is claimed here.

In separate internal audits, the author asked AI systems to check the mathematical
arguments independently of the initial derivations. AI also reviewed the manuscript
and then re-examined the revisions and their implications. These manuscript
reviews were non-blind. The literature reviews did not establish priority. Neither independent human specialist review nor journal
peer review has been documented for this version.

\textbf{Scope of human verification.} At the time of submission, the author
does not understand the mathematical arguments and proofs presented in this paper
and does not claim to have independently verified them. The mathematical results,
proofs, and computational checks were developed with substantial assistance from
generative AI systems. The author initiated the investigation, directed the
research process, selected the results for inclusion, and commissioned separate
AI-assisted checks.

\dheading{Funding}
The author conducted this research independently and received no external
funding. Neither the author's employer nor any affiliated organization
provided research support.

\dheading{Competing interests}
The author declares no competing interests.
\endgroup
\end{document}